\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=26mm,right=26mm,top=22mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A square-root bound for the girth of the ternary Lazebnik--Ustimenko graphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Short cycles in algebraically defined graphs},
 pdfkeywords={girth, Lazebnik--Ustimenko graphs, finite fields, polynomial continued fractions, bounded gaps}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\WW}{\mathcal W}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{doi:\,\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title{\bfseries A square-root bound for the girth of the\\ternary Lazebnik--Ustimenko graphs}
\author{Bernardo Quintero\\[-1pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The Lazebnik--Ustimenko graphs over the field of three elements
can have girth strictly above the classical lower bound. The
qualitative asymptotic $G(k,3)\sim k$ is known; we prove that the
excess is $O(\sqrt{k})$ in dimension $k$. Together with recent
external results, this gives a uniform estimate over all finite
fields of order at least three.
The main step is to build polynomial continued fractions of suitable
lengths using just two nonzero coefficients. An arithmetic construction
with permutations shows that the available lengths have bounded gaps.
We also give a shorter proof with an explicit error of order $k^{2/3}$
and show that whole returning words in a specified substitution
family incur a square-root loss at infinitely many dimensions.
\end{abstract}

\section{Introduction}

A shortest cycle in $D(4,3)$ has twelve edges, four more than the
usual lower bound. How large can this discrepancy become as the
dimension grows?

Write $G(k,q)$ for the girth of the Lazebnik--Ustimenko graph
$D(k,q)$ over $\FF_q$, where $k\ge2$ and $q$ is a prime power.
The graph is bipartite and $q$-regular, with $q^k$ vertices on each
side. Its triangular incidence equations allow one to follow a walk
by specifying a single field element at each step. Over $\FF_3$ a
walk that never turns back has just two choices at each step after
the first.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that, for every $k\ge2$,
\[
             2\lceil k/2\rceil+4\le G(k,3)\le k+C\sqrt{k}.
\]
\end{theorem}

The lower bound is due to Lazebnik and Ustimenko~\cite{LU} for all
$q$. See also Taranchuk~\cite{T} and Lazebnik and Wang
\cite[Theorem~45]{LW}. The constant in our upper bound is very
large. We give a second argument for use at finite dimensions.

\begin{theorem}\label{thm:effective}
For every $k\ge2$,
\[
                 G(k,3)\le k+2+\frac{17}{2}(k+2)^{2/3}.
\]
\end{theorem}

One can often do much better by making the few integer choices in
the proof directly. For example, when $k=999\,996$ we get a cycle
of length at most $1\,003\,104$.

\subsection{The ternary question}

For $q\ge4$, Conjecture~46 of Lazebnik and Wang~\cite[p.~41]{LW}
predicts equality in the lower bound for every $k$, extending an
earlier conjecture for $q\ge5$~\cite{F}. For $q=3$ they ask instead
for the girth in every dimension~\cite[Problem~47, p.~42]{LW}.
Their Table~4 summarizes known values, including the example above
in dimension four and results of Xu, Cheng and Tang~\cite{X}. Hughes
\cite[Theorem~23]{H} gives a table through dimension $50$, using
five exhaustive computations for lower bounds.
The qualitative asymptotic $G(k,3)/k\to1$ was already established
in AFTD's verified theorem~\cite{Q}, using dyadic lifting from
Xu, Cheng and Tang~\cite[Theorem~2 and (36), arXiv version]{X}.
Their Theorem~4 also gives $G(k,3)\le2(k+4)$ for $k\ge3$.
Theorem~\ref{thm:main} supplies the quantitative $O(\sqrt{k})$ error;
the exact values in Problem~47 remain open in general.

Two recent, unrefereed external results put the ternary estimate
in perspective. Zhang, Meng, Cheng, Tang and Ji~\cite[Theorem~1]{Z}
prove the conjectured equality for even $q\ge4$ in a December 2026
preprint. For odd $q\ge5$, AFTD's online note~\cite{A}, with
Lean-verified theorem \texttt{lu\_uniform\_girth\_sqrt} and AI-drafted
exposition, gives
\[
               G(k,q)\le k+4+241\lceil\sqrt{k+4}\rceil
\]
and explicitly raises the square-root question for $q=3$ in its
Section~5. Combining these results with Theorem~\ref{thm:main}
gives the following consequence, conditional on these external
results and outside the formalization accompanying this paper.

\begin{corollary}\label{cor:uniform}
For all $k\ge2$, uniformly over prime powers $q\ge3$,
\[
                          G(k,q)=k+O(\sqrt{k}).
\]
\end{corollary}

The restriction on $q$ is necessary. For $q=2$ the girth is the
least power of two at least $k+4$; see~\cite[Section~1]{Z}, which
credits Cheng, Chen and Tang (2014).

\subsection{Why bounded gaps suffice}

Our starting point is the substitution of walks in~\cite{A} and
the two simultaneous polynomial tests in~\cite{S}. In that method
a path of length $2d-1$ with a prescribed monomial in its transfer
matrix turns a short word into a much longer one. Over $\FF_3$ we
can start with a word of length $2P$ for any power $P$ of three.
The resulting word has length $4Pd$ and closes if
\begin{equation}\label{eq:target}
                     4(P-1)d\ge k+2 .
\end{equation}
Taking $P$ of order $\sqrt k$ balances two costs. Replacing $P-1$
by $P$ costs $4d$ edges. Rounding $d$ up by one costs $4P$ edges.
Thus even a bounded amount of rounding in $d$ is affordable.

The all-size construction in~\cite{S} uses a choice of coefficients
unavailable over $\FF_3$. We allow the sizes themselves to vary.
The chain step $x\mapsto2x-y$ and its single-coefficient-shift
reversal identity come from~\cite[Section~4]{S}. At size $x$ we
can double, or reach $2x-y$ using an earlier value $y$. The two signs in $\FF_3$ suffice
if each such value is spent at most once and some simple spacing
conditions hold. The main arithmetic issue is to prove that these
restrictions still leave bounded gaps. We do so by assigning earlier
values to later steps in many different orders.

Section~\ref{sec:walk} gives the walk calculation and
Section~\ref{sec:chain} constructs the paths. Section~\ref{sec:gaps}
proves the bounded-gap theorem and hence Theorem~\ref{thm:main}.
Readers interested in the explicit bound can go directly from
Section~\ref{sec:chain} to Section~\ref{sec:finite}.
Section~\ref{sec:obstruction} proves a square-root limitation for
the specified class of iterated substitutions, not for the girth itself. Section~\ref{sec:verification} describes the
formal proofs.

\section{When does a word close?}\label{sec:walk}

\subsection{From coordinates to matrices}

We use the positive coordinates of~\cite[Proposition~38,
Section~6.1, p.~37]{LW}. The vertex classes are disjoint copies of
$\FF_q^k$. A point $u$ and a line $l$ are adjacent if and only if, writing $x=u_1$ and $y=l_1$, we have
\begin{equation}\label{eq:graph}
 u_2+l_2=xy,\qquad u_3+l_3=xl_2,\qquad
 u_i+l_i=\begin{cases}
   y u_{i-2} & i\equiv0,1\pmod4,\\
   x l_{i-2} & i\equiv2,3\pmod4
 \end{cases}\quad(i\ge4).
\end{equation}
We stop at $i=k$. This is also the model $\Lambda_{k,q}$ in
\cite[Section~2]{Z}, with $\ell_0=y$, $r_0=x$, $\ell_1=l_2$,
$r_1=0$ and $(\ell_i,r_i)=(l_i,u_i)$ for $i\ge2$.

At a point we can change the incident line by adding $a$ to $y$.
At a line we can change the point by adding $a$ to $x$.
In either case the remaining coordinates follow uniquely.
Starting with a vertex and an incoming edge, change the edge and
cross the new edge to its other endpoint. A word $w=(a_1,\ldots,a_n)$
records $n$ such steps. Unless otherwise specified, the letters
are nonzero, so there is no immediate reversal.

Here is the matrix calculation for an arbitrary incoming edge.
For a walk from the zero edge see also~\cite[Section~3.2]{H}.
Extend the coordinates indefinitely subject to~\eqref{eq:graph},
choosing the further $u_i$ freely, and put
\begin{equation}\label{eq:matrix}
 M=\begin{pmatrix}
 1+u_2X^2+\sum_{j\ge0}u_{4j+6}X^{2j+4} &
 yX+\sum_{j\ge0}l_{4j+4}X^{2j+3} \\
 xX+\sum_{j\ge0}u_{4j+3}X^{2j+3} &
 1+l_2X^2+\sum_{j\ge0}l_{4j+5}X^{2j+4}
 \end{pmatrix}.
\end{equation}
If $P,Q$ denote the columns, then $P$ and $Q-yXP$ depend only on
the point. For instance $[X^3](Q-yXP)_1=l_4-yu_2=-u_4$.
Likewise $Q$ and $P-xXQ$ depend only on the line. Hence the
changes act on the right by
\[
             U(a)=I+aXE_{12},\qquad V(a)=I+aXE_{21},
\]
respectively. The constant term of $M$ is $I$.

Set $D=\lceil k/2\rceil+2$. The entries of $M$ modulo $X^D$
determine the edge. Indeed, for $i\ge2$, the coefficients of
$X^{i+1}$ in the bottom and top rows give one coordinate at
indices $2i-1$ and $2i$, respectively, and~\eqref{eq:graph}
recovers its partner. The two labels and $u_2,l_2$ are read first.
Conversely, the edge determines all these coefficients except
possibly the last top-row coefficient when $k$ is odd.

For a letter $a$ and a word $w$ put
\[
 H(a)=\begin{pmatrix}aX&1\\1&0\end{pmatrix},\quad
 S=H(0),\quad T(w)=H(a_1)\cdots H(a_n).
\]
For even $n$, this is the alternating product
$U(a_1)V(a_2)\cdots V(a_n)$ starting at a point. Starting at a line
gives $ST(w)S$. We call the largest $N$ with
$T(w)\equiv I\bmod X^N$ the \emph{precision} of an even word,
taking it to be infinite for the identity.

\begin{lemma}\label{lem:return}
A nonempty even word of precision at least $D$ returns to its
initial edge and yields $G(k,q)\le |w|$.
Conversely, a word of length $2r$ going around a cycle from a point
has $r\ge D$.
\end{lemma}
\begin{proof}
The first assertion follows by multiplying~\eqref{eq:matrix}.
A shortest nonempty closed segment of the resulting walk is a
cycle, since no two successive steps reverse one another.

For the converse take as incoming edge the last edge of the cycle.
The difference $MT(w)-M$ is zero modulo $X^D$ except possibly in
the top row at degree $D-1$. Multiplication by $M^{-1}$ preserves
this property. Indeed the lower left entry of $M^{-1}$ is divisible
by $X$, so any top-row error of order $D-1$ enters the bottom row
only at order $D$ or higher. In particular the bottom row of
$T(w)$ is $(0,1)$ modulo $X^D$.

Split the product of changes into two halves $L,R$ of length $r$.
The bottom rows of $L$ and $R^{-1}$ then agree modulo $X^D$.
The first change in $L$ is upper triangular, so its bottom row has
degree at most $r-1$ after all $r$ factors. The product $R^{-1}$
starts with a lower triangular change and alternates. Taking the
linear term of each factor gives a nonzero bottom-row entry of
degree $r$. Thus $r\ge D$.
\end{proof}

The same comparison shows that the precision of a nonempty word
of length $2r$ is at most $r$ even if its first letter is allowed
to vanish. We use this observation when the final edge differs from the
initial one.

\subsection{Substituting a path}

We now work over $\FF_3$. A \emph{monomial path of size $d$} is a
word $u$ of length $2d-1$, for an integer $d\ge1$, with
\[
 T(u)=\begin{pmatrix}C_u&*\\B_u&*\end{pmatrix},
 \qquad C_u=cX^{2d-1},\quad c\ne0.
\]
Put
\[
              J_u=\begin{pmatrix}1&B_u\\0&C_u\end{pmatrix},
              \qquad Y_u=XC_u.
\]
We recall the substitution behind~\cite{A}, recording the matrix
identity since we also need a converse estimate.

\begin{lemma}\label{lem:inflate}
Let $u$ be a monomial path of size $d$.
Replace each consecutive pair $(r,s)$ of an even word $w$ by
$(r,u,-s,-u^{\rev})$, where the last block reverses $u$ and
negates each letter. The resulting word $v$ has length $2d|w|$
and satisfies
\begin{equation}\label{eq:inflate}
                    T(v)J_u=J_u T(w)(Y_u).
\end{equation}
If $w$ has precision at least $N\ge1$, the precision of $v$ is
at least $2d(N-1)+1$.
\end{lemma}
\begin{proof}
Write $T(u)=\left(\begin{smallmatrix}C&D'\\B&E\end{smallmatrix}\right)$.
By symmetry of each $H(a)$ and parity of its product,
$T(-u^{\rev})=\left(\begin{smallmatrix}-C&B\\D'&-E\end{smallmatrix}\right)$.
As $CE-BD'=-1$, multiplication gives
\[
 T(u)H(-s)T(-u^{\rev})=
 \begin{pmatrix}sXC^2&1-sXCB\\1+sXCB&-sXB^2\end{pmatrix}.
\]
Multiplying on the left by $H(r)$ and on the right by $J_u$
gives $J_u(H(r)H(s))(XC)$. This proves~\eqref{eq:inflate} pair
by pair, even for zero letters. Subtract $J_u$ and multiply on
the right by its adjugate. Every entry of $C_u(T(v)-I)$ is
divisible by $X^{2dN}$, proving the estimate.
\end{proof}

\begin{proposition}\label{prop:budget}
Suppose a monomial path of size $d$ exists. For every power
$P=3^s$, $s\ge1$, satisfying $4(P-1)d\ge k+2$, we have
$G(k,3)\le4Pd$.
\end{proposition}
\begin{proof}
Use $2P$ copies of $1$ as the starting word. Since
$H(1)^2-I=XH(1)$, raising both sides to the power $P$ gives
$H(1)^{2P}-I=X^PH(1)^P$. Lemma~\ref{lem:inflate} now gives
precision at least $2d(P-1)+1\ge D$. Apply Lemma~\ref{lem:return}.
\end{proof}

\section{Building paths with two signs}\label{sec:chain}

Start with the integer $1$, an initial gap of $1$ and the single
available target $1$. At a term $x$ with last gap $g$ there are
two possible moves.
\begin{itemize}
\item Double $x$. The new value $2x$ becomes an available target.
\item Choose an available target $y$ with $2y\le x$ and $y\le g$.
Append $2x-y$ and remove $y$ from the available set. This move
creates no new target.
\end{itemize}
In either case the new gap is the increase in the term. Call the
sequence a \emph{chain} and any possible last term \emph{attainable}.
For example, $1,2,4,8,14,27$ uses targets $2$ and $1$ in its last
two moves.

\begin{proposition}\label{prop:chain}
Every attainable $d$ admits a monomial path of size $d$ over $\FF_3$.
\end{proposition}

The proof has two parts. First we keep a family of polynomials
in which certain signs can be chosen independently. Each new step
can use one of these signs. We then turn the final polynomial into
a word by the Euclidean algorithm. The simultaneous tests and single-coefficient reversal step are
from~\cite[Section~4]{S}; the parity-split Euclidean conversion is
from~\cite[Section~4]{A}. Lemma~\ref{lem:sign} specializes the step
to $\FF_3$ by using each target once, freeing the two signs. We
include the conversion to show the role of the two consecutive powers.

\subsection{A sign for each available target}

For an integer $h\ge0$, say that $B\in\FF_3[X]$
\emph{passes at $h$} if for every integer
$0\le t\le h$ the conditions
\begin{equation}\label{eq:split}
 f\equiv Bg\pmod {X^h},\qquad \deg f<h-t,\qquad\deg g<t
\end{equation}
force $f=g=0$. We take $\deg 0=-\infty$. Say that $B$ is
\emph{good at $x$} if it passes at $x$ and $x-1$.

\begin{lemma}\label{lem:sign}
For any chain ending at $x$ the polynomial
\[
                        B=\sum_{s}\epsilon_s X^{x-s}
\]
is good at $x$. Here $s$ ranges over all terms of the chain.
Give each available target either sign independently, each used
target sign $-1$, and every other term sign $+1$.
\end{lemma}
\begin{proof}
At $x=1$ either nonzero constant works. Suppose the next term is
$z=2x-y$, with $y=0$ denoting a doubling. Set $j=x-y$.
The new polynomial is $Q=c+X^j B$. In a doubling $c$ is arbitrary
in $\{1,-1\}$. When $y>0$ we must take $c=1$ and $\epsilon_y=-1$
in the old polynomial.

We need two good polynomials at $x$. In addition to $B$ take
\[
                         B'=B-cX^j.
\]
For a doubling this has the same residue as $B$ modulo $X^x$.
Otherwise its coefficient at $X^{x-y}$ changes from $-1$ to
$-1-1=1$ in $\FF_3$. That sign was free before the move. This is
the point of using a target only once.

Both polynomials are congruent to the same sign modulo $X^y$,
since the previous gap is at least $y$ and $j\ge y$. With
$R=-c+X^jB'$ we therefore have
\begin{equation}\label{eq:dual}
          QR+1=X^{2j}(BB'-1)\equiv0\pmod{X^z}.
\end{equation}
For $h=z$ or $z-1$ consider first a split~\eqref{eq:split} for $Q$
with $2t\le h$. We have $t\le h-j$ in both cases, since
$h=2j+y$ or $2j+y-1$. Now $X^j$ divides $f-cg$ and $\deg(cg)<t\le h-t$.
Thus $f-cg=X^jf'$ with
$\deg f'<h-j-t$, and $f'\equiv Bg\bmod X^{h-j}$.
As $h-j$ is $x$ or $x-1$, this forces $f'=g=0$.
The same argument works for $R$ using $B'$. Finally, if $2t>h$,
then $f\equiv Qg$ gives $-g\equiv Rf$ by~\eqref{eq:dual}.
This is the split for $R$ with parameter $h-t$. The two halves
together prove the induction.
\end{proof}

\subsection{From two tests to a continued fraction}

\begin{proof}[Proof of Proposition~\ref{prop:chain}]
Take $B$ from Lemma~\ref{lem:sign} with $x=d$ and put
$h=2d-1$. We claim $A=B(X^2)$ passes at $h$. Separate the even and
odd powers in $f\equiv Ag\bmod X^h$ and replace $X^2$ by $X$.
The even parts satisfy the split for $B$ at $d$ with parameter
$\lceil t/2\rceil$, and the odd parts the split at $d-1$ with
parameter $\lfloor t/2\rfloor$. Indeed the numbers of allowed
coefficients of $f$ in the two parts are $d-\lceil t/2\rceil$
and $d-1-\lfloor t/2\rfloor$, respectively. This proves the claim.

Run the Euclidean algorithm with $r_0=X^h$, $r_1=A$. Keep track
of $u_0=0,u_1=1$ by the same divisions, so that
\[
 r_{i-1}=q_i r_i+r_{i+1},\qquad
 u_{i+1}=u_{i-1}-q_i u_i,\qquad r_i\equiv Au_i\pmod{X^h}.
\]
At each index $1\le i\le h$ we have
\[
                      \deg r_i=h-i,\qquad\deg u_i=i-1.
\]
In fact $\deg r_1\le h-1$ and any smaller degree violates the
split at $t=1$. Once the degrees are known through $i<h$,
the quotient $q_i$ is linear, so $\deg u_{i+1}=i$. Any drop of
more than one in the remainder violates the split at $t=i+1$.
The last nonzero remainder $r_h$ is constant.

Successive remainders alternate between odd and even polynomials.
Indeed $r_0$ is odd and $r_1$ is even, and subtracting a multiple
of $Xr_i$ cancels the leading term of $r_{i-1}$ and leaves no
term of degree $\deg r_i$. Hence each $q_i=a_iX$ with $a_i\ne0$,
including the final division by $r_h$. Reading the divisions
backwards gives
\[
             \binom{X^h}{A}=H(a_1)\cdots H(a_h)\binom{r_h}{0}.
\]
The first entry gives the required monomial.
\end{proof}

For the example in the introduction, use the chain
\[
          1,\ 2,\ 4,\ 8,\ 16,\ 32,\ 64,\ 96,\ 176,\ 344.
\]
The last three targets are $32,16,8$. With $P=729$ the guaranteed
precision is $500\,865$. Proposition~\ref{prop:budget} gives
$G(999\,996,3)\le 4\cdot729\cdot344=1\,003\,104$.

\section{Bounded gaps between attainable sizes}\label{sec:gaps}

\begin{theorem}\label{thm:gaps}
There is a constant $C_0$ such that for every real $x\ge1$ some
attainable integer belongs to $[x,x+C_0]$.
\end{theorem}

The proof uses two parts of a chain. Early doublings make a list
of targets. In a final string of doublings we choose where to
subtract each of them. Subtracting $y$ with $v$ steps to go
decreases the endpoint by $2^vy$. Assigning $m$ different targets
to $m$ different positions in all possible orders can thus give
$m!$ choices. We exploit this surplus of choices to fill an interval
at successively finer scales.

\subsection{Preparing targets}

We can multiply any attainable number by any member of
\[
                  \mathcal M=\{2^a6^b:a,b\ge0\text{ integers}\}.
\]
Indeed, for multiplication by six take $x,2x,4x,6x$, using only
the new target $2x$. Neither multiplier uses a target already
available at $x$.

For any $\eta>0$, every sufficiently large real $z$ admits
$M\in\mathcal M$ with $z\le M\le(1+\eta)z$. To see this, use the
irrationality of $\log_2 6$. A finite initial segment of its
multiples modulo one meets every arc of length
$\min(1,\log_2(1+\eta))$. Choose the fractional part first, then
use a power of two to adjust the integer part. For large $z$ the
required exponent is nonnegative for every one of the finitely
many choices. Applying this to $z/2$ allows us to insist that the
last operation be a doubling.

\begin{lemma}\label{lem:prepare}
Given $U\ge1$ and $\epsilon>0$, there is an integer $t\ge1$ with the
following property. Take any nonempty finite increasing list of integer
exponents $p_i$, a positive integer $l$, and an integer $T$, with
\[
 p_1\ge t,\qquad p_{i+1}\ge p_i+l+t,\qquad
 T\ge p_{\mathrm{last}}+l+t.
\]
For any $\alpha_i\in[1,U]$ a chain can reach a value $H$ by a
doubling, with $2^T\le H<2^{T+1}$, leaving available the distinct
targets
\[
        Y_i,\ 2Y_i,\ \ldots,\ 2^{l-1}Y_i,\qquad
        |Y_i/2^{p_i}-\alpha_i|\le\epsilon ,
\]
all at most $H/2$.
\end{lemma}
\begin{proof}
Use the multiplier estimate with
$\eta=\min(1,\epsilon/U)$. From the current value $E$ aim at
$\alpha_i2^{p_i}$ by applying that estimate to $\alpha_i2^{p_i}/E$.
End with a doubling to reach $Y_i$, then double another $l-1$
times. The resulting value is at most $U2^{p_i+l}$, so the next
ratio is at least $2^t/U$. Taking $t$ large enough makes this work
at every stage, including the first from $E=1$. It also leaves us
strictly below $2^T$. Double up to the first $H\ge2^T$. The
earlier targets survive and are at most the value just before $H$.
\end{proof}

After reaching $H$, append $n$ steps, numbered backwards from $n-1$
to $0$. At distinct positions $v$ subtract distinct prepared
targets $y_v$ and double at all remaining positions. Every choice
is legal, since the current value stays at least $H$ and the gap
at least $H/2$. The resulting integer is
\begin{equation}\label{eq:tail}
                           d=2^nH-\sum_v2^v y_v .
\end{equation}

\subsection{Making a dense set of digits}

We next specify the contributions we want in~\eqref{eq:tail}.
All constants in this subsection are fixed once and for all.
The large value of $m$ makes a single counting inequality easy.
Set
\begin{align*}
 m&=2^{81}, & K&=m^3, & G&=2K,\\
 L&=8Gm, & b&=L+m, & B&=2^b .
\end{align*}
Here $G$ by itself counts groups of targets, and $B$ is the radix.
Put $A=2K\,2^{m^2}$ and $I=[A+1/3,A+2/3]$.
We have $A+2<2^K$ and $A+1\le B/4$.
For a permutation $\pi$ of $\{0,\ldots,m-1\}$ let
\[
                  d_\pi=\sum_{i=0}^{m-1}2^{mi+\pi(i)} .
\]
Its binary expansion has one $1$ in each block of $m$ places.
Thus all $m!$ codes are distinct and smaller than $2^{m^2}$.

\begin{lemma}\label{lem:digits}
There are real coefficients $\alpha_\ell\in[1,2^K]$ for
$0\le\ell<G$ and an $\epsilon>0$ such that the following holds
whenever $|a_\ell-\alpha_\ell|\le\epsilon$ for every $\ell$.
For every $y\in I$ one can choose permutations $\pi_\ell$ and
bits $e_u\in\{0,1\}$ so that
\begin{equation}\label{eq:digits}
 D=\sum_{\ell=0}^{K-1}a_\ell d_{\pi_\ell}
       +\sum_{u=0}^{K-1}a_{K+u}e_u
             \qquad\text{satisfies}\qquad B(y-D)\in I .
\end{equation}
\end{lemma}
\begin{proof}
Take a prime $p$ with $256B<p\le512B$ by Bertrand's postulate.
Let $\mathcal V\subset\FF_p^K$ consist of all vectors of $K$
permutation codes. No two codes coincide modulo $p$. Moreover
\[
 \log_2|\mathcal V|=K\log_2(m!)\ge40mK>2b+18\ge2\log_2 p,
\]
using just the last $m/2$ factors of $m!$.

Some linear functional on $\FF_p^K$ takes every value on
$\mathcal V$. Indeed, for $z$ uniform in $\FF_p^K$, two distinct
vectors have the same dot product with $z$ with probability $1/p$.
Including equal pairs, the expected fraction of ordered pairs
with equal images is
\[
            \frac1p+\frac{1-1/p}{|\mathcal V|}<\frac1{p-1}.
\]
If one value is missing, the sum of squares of the fibre sizes
is at least $|\mathcal V|^2/(p-1)$ by Cauchy--Schwarz. This proves
the assertion.

Fix such a $z$, use representatives in $[0,p-1]$, and set
\[
           \alpha_\ell=1+z_\ell/p\quad(\ell<K),\qquad
           \alpha_{K+u}=2^u\quad(0\le u<K).
\]
At these coefficients the first sum in~\eqref{eq:digits} lies in
$(0,A)$ and takes every multiple of $1/p$ modulo one. The second
sum supplies any integer from $0$ to $2^K-1$. Together they
attain every multiple of $1/p$ in $[A,A+1]$. Indeed, subtracting
a first sum with the prescribed residue leaves a nonnegative integer
at most $A+1<2^K$.

There are finitely many sums, so we can choose $\epsilon>0$ small
enough that each moves by at most $1/(256B)$. Every point of
$[A,A+1]$ is then within $1/(128B)$ of a perturbed sum. For
$y\in I$ apply this to $y-(A+1/2)/B$, which lies in $[A,A+1]$
since $A+1\le B/4$. The new remainder $B(y-D)$ is within $1/128$
of the centre of $I$.
\end{proof}

\subsection{Placing the targets}

It remains to fit many digits into a single chain. For one
permutation we would like to assign targets proportional to
$2^{\pi(i)}$ to positions spaced $m$ apart. This produces the
powers $2^{mi+\pi(i)}$. The difficulty is that two different
digits must never use the same target or the same position.
We arrange the successive groups of targets in disjoint blocks
and use residues to separate the positions.

Take $t$ from Lemma~\ref{lem:prepare} for $U=2^K$ and the tolerance
of Lemma~\ref{lem:digits}. Define
\[
               S=4bL(t+1),\qquad W=2GS,\qquad R=2W/b .
\]
Here $R$ is an integer and
\begin{equation}\label{eq:room}
 L+mR+t<S/2,
\end{equation}
since $mR=LS/(2b)$ and $S/2-mR=2mL(t+1)$.
Fix any integer $J\ge1$. We realize $JR$ digits in $J$ successive
blocks, with $G$ groups in each block.

\begin{lemma}\label{lem:schedule}
For $n=(J+2)W$ there is an $H$ in
$[2^{(J+1)W},2^{(J+1)W+1})$ such that every expression
produced by the following choices is attainable. Its value is
\begin{equation}\label{eq:all}
        2^nH-2^{2W}\sum_{j=0}^{J-1}\sum_{r=0}^{R-1}B^{jR+r}D_{jr}.
\end{equation}
In each block $j$ the coefficients satisfy
$|a_{j\ell}-\alpha_\ell|\le\epsilon$. They are fixed before the
permutations and bits in all the digits $D_{jr}$ are chosen
independently as in~\eqref{eq:digits}. All the expressions
in~\eqref{eq:all} are integers.
\end{lemma}
\begin{proof}
For block $j$ and group $\ell$ set
\[
     a=(j\bmod 3)G+\ell,\qquad
     c_{j\ell}=\lfloor a/m\rfloor m^2+(a\bmod m).
\]
For different labels $a<3G$ the sets
$\{c_{j\ell}+mi:0\le i<m\}$ are disjoint in $[0,L)$.
Indeed the quotient by $m^2$ and the residue modulo $m$ recover
the label, and $m$ divides $G$.

Prepare $mR$ targets for each $(j,\ell)$ starting at exponent
\[
                   p_{j\ell}=(j+1)W+\ell S+S/2-c_{j\ell}.
\]
In lexicographic order, successive exponents differ by more than
$S-L$, also across blocks since $W=2GS$. The first is greater than
$t$ and the last is below $JW+W/2$. By~\eqref{eq:room},
Lemma~\ref{lem:prepare} applies with $T=(J+1)W$. Write the targets
and resulting coefficients as
\[
       Y_{j\ell}2^u\quad(0\le u<mR),\qquad
       a_{j\ell}=Y_{j\ell}/2^{p_{j\ell}}.
\]

For digit $r$ of block $j$, in a permutation group $\ell$ assign
target $Y_{j\ell}2^{mr+\pi_\ell(i)}$ to position
\begin{align}
 v&=2W+b(jR+r)-p_{j\ell}-mr+mi \notag\\
  &=(j+1)W-\ell S-S/2+Lr+c_{j\ell}+mi .
 \label{eq:slot}
\end{align}
In a bit group use just $i=\pi_\ell(i)=0$ if the bit is $1$, and
use nothing otherwise. Multiplying the chosen target by $2^v$
gives the contribution
$2^{2W}B^{jR+r}a_{j\ell}2^{mi+\pi_\ell(i)}$.

The target indices within a group are distinct because the
permutations are bijections and different $r$ use disjoint blocks
of $m$ indices. To check positions, first note that
\[
                       jW<v<(j+3)W .
\]
Indeed $\ell S+S/2<W/2$ and $Lr+c_{j\ell}+mi<LR<2W$.
Thus all positions lie in $[0,n)$ and blocks at distance at least
three cannot interfere. As $W$ and $S/2$ are multiples of $L$,
the residue of $v$ modulo $L$ is $c_{j\ell}+mi$. This determines
the label and $i$, hence also $j,\ell$ among the remaining blocks.
Equation~\eqref{eq:slot} then determines $r$. All choices are
therefore legal in~\eqref{eq:tail}, proving the lemma.
\end{proof}

\subsection{From one interval to all large numbers}

\begin{proof}[Proof of Theorem~\ref{thm:gaps}]
Let $H,n$ be as in Lemma~\ref{lem:schedule}. Consider the interval
\[
          I_J=2^nH-2^{2W} B^{JR-1} I.
\]
Take $x\in I_J$ and write $x=2^nH-2^{2W} B^{JR-1} y$ with $y\in I$.
Choose the digits in~\eqref{eq:all} in descending order of their
exponents. At each step, Lemma~\ref{lem:digits} replaces the current
$y$ by $B(y-D)\in I$ using the coefficients for that step. After
$JR$ choices we obtain an attainable $d$ with
\[
                 d-x=\frac{2^{2W}}{B}\,y_{\mathrm{end}},
                         \qquad y_{\mathrm{end}}\in I .
\]
This leaves a positive error at most $C_1=2^{2W}(A+1)/B$,
independent of $J$.

The intervals are very short relative to their distance from zero,
but the proportion is fixed. In fact, put
\[
                Q_J=2^{(2J+3)W},\qquad
                \delta=\frac1{3\cdot2^W B}.
\]
Since $B^{JR}=2^{2JW}$ and $A+1\le B/4$, we have
\[
    I_J=[l_J,u_J]\subset[Q_J/2,2Q_J],\qquad
    u_J-l_J=\delta Q_J .
\]
In particular $u_J/l_J\ge1+\delta/2$.

Choose a threshold $T_0\ge1$ for the multiplier estimate with
$\eta=\delta/2$. Given $x\ge2Q_1T_0$, take $J$ maximal with
$2Q_JT_0\le x$. Then $x/u_J\ge T_0$ and
$x/l_J<4\cdot 2^{2W}T_0$. Hence some $M\in\mathcal M$ belongs to
$[x/u_J,x/l_J]$. Approximate $x/M$ in $I_J$ and multiply the
result by $M$. The error is bounded by $4\cdot 2^{2W}T_0 C_1$.
On the remaining fixed interval the powers of two suffice after
enlarging the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The lower bound follows from Lemma~\ref{lem:return}. For the upper
bound let $R=\lfloor\sqrt{k+4}\rfloor+1$ and choose a power $P$ of
three in $(R,3R]$. Apply Theorem~\ref{thm:gaps} at
\[
                 x=\max\left(1,\frac{k+2}{4(P-1)}\right).
\]
The resulting attainable $d$ satisfies~\eqref{eq:target}.
Propositions~\ref{prop:budget} and~\ref{prop:chain} yield
\[
           G(k,3)\le4Pd\le k+2+\frac{k+2}{P-1}+4P(C_0+1)
                              =k+O(\sqrt k).\qedhere
\]
\end{proof}

\section{A shorter route to an explicit bound}\label{sec:finite}

It is easier to approximate a number by a product of two
attainable numbers. This loses accuracy but avoids the large
constants in Section~\ref{sec:gaps}.

\begin{lemma}\label{lem:product}
If $a,b$ are attainable, so are $2ab$ and $4b-1$.
\end{lemma}
\begin{proof}
After reaching $a$, double to $2a$ and follow the chain for $b$
scaled by $2a$. Its initial target is available. Its first step,
if any, is a doubling, after which every gap has the required
scale. This proves the product assertion. Starting instead at
$1,2$ and following the chain for $b$ scaled by two gives $2b$,
leaving $1$ available. Targeting $1$ now gives $4b-1$.
\end{proof}

\begin{lemma}\label{lem:explicitgaps}
For every real $x\ge1/4$ some attainable $d$ satisfies
\[
                     x\le d\le x+2\sqrt{2x}.
\]
\end{lemma}
\begin{proof}
Starting with $(0,1)$ allow the two moves
\[
 (i,b)\longmapsto(i+1,2b),\qquad
 (i,b)\longmapsto(i+2,4b-1).
\]
Each numerator $b$ is attainable and at most $2^i$. Associate to
the pair the interval
\[
                      I(i,b)=2^{-i}[b-1/3,b].
\]
After removing the factor $2^{-i}$, the child intervals are
$[b-1/6,b]$ and $[b-1/3,b-1/4]$. They leave a gap. We show that
multiplying two such intervals removes the gap if we always
subdivide the side with smaller numerator.

Start with two copies of $I(0,1)$, whose product is $[4/9,1]$.
At any stage write the two pairs as $(i,b)$ and $(j,c)$ with $b\le c$,
maintaining $c<4b$. The two child products cover the parent because
\[
                (b-1/4)c\ge(b-1/6)(c-1/3)
                \quad\Longleftrightarrow\quad 12b-3c\ge2.
\]
This follows from integrality and $c<4b$. Each new numerator is
strictly between $c/4$ and $4c$, so the rule can be repeated after
reordering. Thus any chosen $y\in[4/9,1]$ stays in a nested sequence
of products. Both numerators eventually exceed any prescribed
threshold $M$. While one is below $M$, the sum
$(M-b)_++(M-c)_+$ decreases, where $z_+=\max(z,0)$.

In particular, for any $n,m\ge1$ continue until the two indices
are at least $n,m$, respectively, keeping track of the identities
of the two sides. Write $y=uv$ with $u,v$ in the final intervals.
On the first side look back to the first index at least $n-1$.
Since each move raises the index by one or two, the index there is
$n-1$ or $n$. The right endpoint is $a/2^n$ with $a$
attainable, doubling the numerator if necessary. By nesting, and
likewise on the second side, we get
\[
       0\le a/2^n-u\le\frac2{3\cdot2^n},\qquad
       0\le b'/2^m-v\le\frac2{3\cdot2^m}
\]
for attainable $a,b'$. Both right endpoints are at most one.

For $x>4$ choose $2^r\le x<2^{r+1}$, set $n=\lfloor r/2\rfloor$,
$m=r-n$, and apply this construction to $y=x/2^{r+1}\in[1/2,1)$.
Lemma~\ref{lem:product} gives an attainable $d=2ab'$ with
\[
       0\le d-x\le\tfrac43(2^n+2^m)\le2\sqrt{2x}.
\]
The last inequality follows by considering $r$ even and odd.
For $1/4\le x\le4$ round up to the next member of $\{1,2,4\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:effective}]
Write $X=k+2$. For $X\ge27$ choose a power $P$ of three with
$X^{1/3}/3<P\le X^{1/3}$. Then $P\ge3$ and we may apply
Lemma~\ref{lem:explicitgaps} at $x=X/(4(P-1))$. With
$z=P/X^{1/3}$, Propositions~\ref{prop:budget} and~\ref{prop:chain}
give
\begin{align*}
 G(k,3)&\le 4Pd
      \le X+\frac X{P-1}+4\sqrt2\,P\sqrt{\frac X{P-1}}\\
       &\le X+X^{2/3}\left(\frac3{2z}+4\sqrt{3z}\right),
\end{align*}
using $P-1\ge2P/3$. The parenthesis is at most $17/2$.
Indeed, for $w=\sqrt{3z}\in[1,\sqrt3]$ this is equivalent to
$(w-1)(8w^2-9w-9)\le0$. The quadratic is increasing and still
negative at $7/4$.

For $4\le X<27$ take $P=3$ and $d=\lceil X/8\rceil$.
All four possibilities for $d$ are attainable. Then
$4Pd\le3X/2+12$ and $X/2+12\le(17/2)X^{2/3}$,
since $X^{1/3}\le3$ and $X^{2/3}\ge2$.
\end{proof}

\section{The cost of iterating the substitution}\label{sec:obstruction}

Could we reduce the square-root error by using several substitutions,
choosing a different starting word, or requiring only a return to
the initial vertex? Here is a limitation that allows all three
changes. It concerns the length of a whole returning word. A shorter
cycle inside a walk, or a construction of a different kind, is
outside its scope. In particular it gives no lower bound of
order $\sqrt{k}$ for $G(k,3)-k$.

For an integer $A\ge1$ let $\WW_A$ be the smallest family of words
over $\FF_3^\times$ with the following properties.
\begin{itemize}
\item It contains every word of length $2a3^s$ with $1\le a\le A$
and $s\ge0$.
\item With $w$ it contains $www$.
\item With $w$ it contains every $v$ of length $2d|w|$ satisfying
\eqref{eq:inflate} for some monomial path $u$ of size $d$.
\end{itemize}
In particular the explicit replacements in Lemma~\ref{lem:inflate}
are allowed. All words used in the proof of Theorem~\ref{thm:main}
to obtain the upper bound belong to $\WW_1$. More precisely,
for some constant $C$, every $k\ge2$ has a returning word in
$\WW_1$ of length at most $k+2+C(\lfloor\sqrt{k+4}\rfloor+1)$,
as in the construction proving Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:obstruction}
Fix $A\ge1$. Let $h=3^m$ for an integer $m\ge0$, and put $k=(2Ah+1)h$.
If $v\in\WW_A$ returns to its starting vertex in $D(k,3)$, from
either side and with any initial edge, then
\[
                      |v|\ge k+h\ge k+\sqrt{k/(2A+1)} .
\]
\end{theorem}

As $h$ ranges over powers of three, these dimensions are unbounded
for every fixed $A$. Thus the obstruction occurs above any prescribed
dimension.

Two facts explain the loss. A sequence of substitutions reduces
to just one. A large substitution must lose precision, even if
the leading errors cancel. The dimensions in the theorem leave
no room for a small substitution with an appropriately sized
starting word.

\subsection{Combining substitutions}

\begin{lemma}\label{lem:normal}
Every word in $\WW_A$ is a starting word of length $2a3^s$, or is
obtained from one by a single substitution in the sense of
\eqref{eq:inflate} with the prescribed length.
\end{lemma}
\begin{proof}
If $T(v)J_u=J_uT(w)(Y_u)$, cubing the intertwining relation gives
$T(v)^3J_u=J_uT(w)^3(Y_u)$. Thus we can move every tripling to the
beginning, where it just increases $s$.

Suppose now that a substitution with path $u$ of size $d$ is
followed by one with path $t$ of size $e$. To construct the
combined path, put a zero before $u$, apply the literal replacement
of Lemma~\ref{lem:inflate} with $t$, and delete the initial zero
of the result. This gives a word $p$ with $4de-1$ nonzero letters.
The identity with the initial zero still included reads
\[
                S T(p)J_t=J_t S T(u)(Y_t).
\]
Comparing first columns gives
\[
 C_p=C_t C_u(Y_t),\qquad B_p=B_u(Y_t)+B_t C_u(Y_t).
\]
In particular $p$ is a monomial path of size $2de$, with
$J_p=J_t J_u(Y_t)$ and $Y_p=Y_u(Y_t)$. Substituting these into
the two original identities proves the claim, including the
multiplication of lengths.
\end{proof}

\subsection{How much precision can survive?}

For a nonzero polynomial $f$, write $\ord f$ for the least degree
of a nonzero term. A possible cancellation in~\eqref{eq:inflate}
depends on how long the lower entry $B_u$ of a monomial path
can agree with its constant term.

\begin{lemma}\label{lem:flat}
For a monomial path $u$ of size $d\ge2$ we have
$B_u(0)=1$, $B_u\ne1$ and $\ord(B_u-1)\le d$.
\end{lemma}
\begin{proof}
Every factor at zero is $S$ and the length is odd. Write
$T(u)=LR$ with $d-1$ and $d$ letters, respectively.
From the $(1,1)$ entry of $\operatorname{adj}(L)T(u)$,
\[
                   (\det L)R_{11}=L_{22}C_u-L_{12}B_u.
\]
The left side has degree exactly $d$, since the top degree of
$R_{11}$ comes from multiplying all $d$ nonzero letters.
If $B_u\equiv1\bmod X^{d+1}$, the right side is $-L_{12}$
modulo $X^{d+1}$, since $2d-1\ge d+1$. This is impossible as
$\deg L_{12}<d$.
\end{proof}

Write $w[b]$ for $w$ with $b$ added to its first letter, allowing
this letter alone to become zero. Then $T(w[b])=U(b)T(w)$.
The same correction passes through every substitution,
since
\[
                       U(b)J_u=J_u U(b)(Y_u).
\]

\begin{lemma}\label{lem:loss}
Suppose $v$ is obtained from a word $w$ of length $2n>0$ by
one substitution~\eqref{eq:inflate} with a monomial path $u$ of
size $d$ and $|v|=2d|w|$, where $b\in\FF_3$ and $v,w$ have
nonzero letters.
If $v[b]$ has precision at least $N$, then
\begin{equation}\label{eq:cost}
                       2N+2d\le |v|+2 .
\end{equation}
\end{lemma}
\begin{proof}
For $d=1$ the half-length bound following Lemma~\ref{lem:return}
suffices. Assume $d\ge2$. Write $E=T(w[b])-I$ and let
$X^rK$ be its first nonzero matrix term. We have $1\le r\le n$ by
the same bound. The matrix $K$ has trace zero, by taking the term
of degree $r$ in $\det(I+E)=1$. It is diagonal for even $r$ and
off-diagonal for odd $r$ by parity of the product.

We seek a coefficient that survives before the next degree of $E$
can contribute. Write $B=B_u$ and $C_u=cX^{2d-1}$. Applying~\eqref{eq:inflate}
with the correction and taking the top right entry after clearing
denominators gives
\begin{align*}
 C_u(T(v[b])-I)_{12}
 &=E_{12}(Y_u)+B(E_{22}-E_{11})(Y_u)-B^2 E_{21}(Y_u)\\
 &\equiv c^r X^{2dr}
      \bigl(K_{12}+B(K_{22}-K_{11})-B^2K_{21}\bigr)
                       \pmod{X^{2d(r+1)}} .
\end{align*}
The expression in parentheses has order at most $d$. For even
$r$ its constant term is $-2K_{11}\ne0$. For odd $r$ the constant
term can vanish only when $K_{12}=K_{21}\ne0$. In this case the
expression is a nonzero multiple of $1-B^2$, and $1+B$ has nonzero constant term ($2$ in $\FF_3$). Hence $\ord(1-B^2)=\ord(B-1)\le d$ by Lemma~\ref{lem:flat}.

As $d<2d$, higher terms cannot affect this first nonzero term.
Consequently $N+2d-1\le2dr+d$. Now $r\le n$ and $|v|=4dn$
give~\eqref{eq:cost}.
\end{proof}

\subsection{Returning to a vertex}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Project onto the first $j=2\lfloor k/2\rfloor$ coordinates.
This preserves the changes of labels and the return. In this even
dimension put $N=j/2+2$, so $2N\ge k+3$.

Use the final edge as the incoming edge at the start, compensating
for its changed label by adding some $b$ to the first increment.
At a point, if the old and final line labels are $y,y'$, take
$b=y-y'$. At a line take $b=x-x'$ with the analogous point labels.
The first increment may now be zero. The first outgoing edge and
the rest of the walk stay the same. Now the incoming and final edges agree. Since $j$ is
even,~\eqref{eq:matrix} is determined modulo $X^N$ by that edge.
Cancelling the initial matrix shows that $T(v[b])\equiv I\bmod
X^N$. If the starting vertex is a line the same argument gives
the identity conjugated by $S$, with the same conclusion.

Apply Lemma~\ref{lem:normal}. With $M=2d$ for one substitution and
$M=1$ for none, Lemma~\ref{lem:loss} and the half-length bound give
\[
        |v|=M(2a3^s),\qquad |v|\ge2N+M-2\ge k+1+M .
\]
If $3^s\ge h$, the length is a multiple of $2h$. As
$k=2Ah^2+h$, the next such multiple is $k+h$.
Otherwise $|v|\le2AhM$ forces $M>h$ and again $|v|\ge k+h$.
Finally $k\le(2A+1)h^2$.
\end{proof}

\section{Formal proofs and finite checks}\label{sec:verification}

The accompanying Lean~4.34.1 development starts from the incidence
equations~\eqref{eq:graph}, with two copies of the space of $k$-tuples
as the vertex classes. The girth is the ordinary girth of a simple
graph in Mathlib. The formal proof supplies a cycle before passing
from extended to natural-number girth. In particular no finite
search, table of girths or theorem about a different field is an
input to the ternary bounds.

Here are the main entry points, with the common prefix
\texttt{Ternary.} omitted.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
Result & Lean declaration\\
\hline
Theorem~\ref{thm:main}, both inequalities & \texttt{ternary\_girth}\\
Theorem~\ref{thm:effective}, including the constant & \texttt{effective\_girth}\\
Proposition~\ref{prop:budget} for attainable sizes & \texttt{girth\_from\_attainable}\\
Proposition~\ref{prop:chain} & \texttt{attainable\_path}\\
Theorem~\ref{thm:gaps} & \texttt{bounded\_gaps}\\
Lemma~\ref{lem:explicitgaps} & \texttt{explicit\_gaps}\\
Theorem~\ref{thm:obstruction}, specified dimensions & \texttt{vertex\_obstruction\_at}\\
Unbounded sequence of dimensions & \texttt{vertex\_obstruction}\\
Returning words for the upper bound & \texttt{vertex\_upper}\\
\hline
\end{tabular}
\end{center}
In the last three rows \texttt{VertexReturn} quantifies over a
starting edge and a choice of side. Thus the lower bound applies
as soon as a return is possible. The formalization uses power
series in $X^2$ to store the two parities in~\eqref{eq:matrix}.
The file \texttt{validation/report/statements.txt} gives the
definitions and exact statements. Corollary~\ref{cor:uniform}
uses the external results in~\cite{A,Z} for $q>3$ and lies
outside this formalization.

The separate script \texttt{checks/check.py} constructs small
walks directly from the incidence equations and checks the
polynomial identities independently. For the example in dimension
$999\,996$ it checks the chain and the length calculation without
storing the walk.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.


\clearpage
\begingroup
\small
\begin{thebibliography}{99}
\bibitem{S} AFTD (Auto-Formalizing Theoretical Domains),
\emph{Sparse polynomials that pass every split at two consecutive powers},
OP-3475 online research note, 18 December 2026, Sections~3--4.
\url{https://rainwangphy.github.io/aftd-platform/blog/2026-12-18-op-3475-2/}.

\bibitem{A} AFTD (Auto-Formalizing Theoretical Domains),
\emph{A uniform square-root bound for the excess girth of $D(k,q)$
in odd characteristic}, OP-3475 online research note,
18 December 2026, Sections~3--5. Verified declaration
\texttt{lu\_uniform\_girth\_sqrt}.
\url{https://rainwangphy.github.io/aftd-platform/blog/2026-12-18-op-3475-3/}.

\bibitem{Q} AFTD (Auto-Formalizing Theoretical Domains),
\texttt{lu\_odd\_characteristic\_girth\_limit}, verified theorem,
18 December 2026.
\url{https://rainwangphy.github.io/aftd-platform/d/lu_odd_characteristic_girth_limit/}.

\bibitem{F} Z.~F\"uredi, F.~Lazebnik, \'A.~Seress,
V.~A.~Ustimenko and A.~J.~Woldar,
\doi{10.1006/jctb.1995.1033}{Graphs of prescribed girth and bi-degree},
\emph{J. Combin. Theory Ser. B} \textbf{64} (1995), 228--239.
\printdoi{10.1006/jctb.1995.1033}.

\bibitem{H} T.~B.~Hughes,
\emph{Cycles and exact girths in Lazebnik--Ustimenko graphs},
hexagon:2612.05544v1, manuscript dated 7 December 2026,
posted 21 December 2026.
\url{https://hexagonmath.org/2612.05544v1}.

\bibitem{LU} F.~Lazebnik and V.~A.~Ustimenko,
\doi{10.1016/0166-218X(94)00058-L}{Explicit construction of graphs with
an arbitrary large girth and of large size},
\emph{Discrete Appl. Math.} \textbf{60} (1995), 275--284.
\printdoi{10.1016/0166-218X(94)00058-L}.

\bibitem{LW} F.~Lazebnik and Y.~Wang,
\doi{10.37236/14054}{Some families of graphs, hypergraphs and digraphs
defined by triangular systems of polynomial equations},
\emph{Electron. J. Combin.}, Dynamic Survey 28,
13 February 2026, 70~pp. \printdoi{10.37236/14054}.
\url{https://www.combinatorics.org/ojs/index.php/eljc/article/view/ds28}.

\bibitem{T} V.~Taranchuk,
\doi{10.1016/j.disc.2023.113705}{A simple proof for the lower bound
of the girth of graphs $D(n,q)$},
\emph{Discrete Math.} \textbf{347} (2024), 113705.
\printdoi{10.1016/j.disc.2023.113705}.
\url{https://arxiv.org/abs/2212.13096}.

\bibitem{X} M.~Xu, X.~Cheng and Y.~Tang,
\doi{10.1016/j.ffa.2023.102296}{Girth of the algebraic bipartite
graph $D(k,q)$}, \emph{Finite Fields Appl.} \textbf{92} (2023),
102296. \printdoi{10.1016/j.ffa.2023.102296}.
Preprint version: \url{https://arxiv.org/abs/2209.01896v1}.

\bibitem{Z} C.~Zhang, L.~Meng, X.~Cheng, Y.~Tang and Z.~Ji,
\emph{Proof of the girth conjecture for $D(k,q)$ in characteristic 2},
arXiv:2612.15984v1, submitted 10 December 2026.
\url{https://arxiv.org/abs/2612.15984v1}.
\end{thebibliography}
\endgroup
\end{document}